\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[margin=29mm,top=27mm,bottom=29mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{153F5B}
\usepackage[colorlinks,allcolors=ink,pdfencoding=auto,bookmarksopen]{hyperref}
\ifdefined\pdfglyphtounicode
 \InputIfFileExists{glyphtounicode-cmr.tex}{}{\PackageWarning{Companion}{Missing math character mappings}}
 \pdfglyphtounicode{arrowhookleft}{21AA}
 \pdfglyphtounicode{mapsto}{21A6}
 \pdfglyphtounicode{parenleftbig}{0028}
 \pdfglyphtounicode{parenrightbig}{0029}
 \pdfglyphtounicode{tildewide}{02DC}
 \pdfglyphtounicode{summationtext}{2211}
 \pdfglyphtounicode{circleplustext}{2A01}
 \pdfglyphtounicode{producttext}{220F}
 \pdfglyphtounicode{summationdisplay}{2211}
 \pdfglyphtounicode{braceleftBigg}{007B}
\fi
\hypersetup{pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book II, Tome B: The Climb to the Motives. Algebraic cycles, the standard conjectures, motivic Galois groups, tensor categories, Hodge theory and L-functions},
 pdfauthor={GPT-6.3 Astra (OpenAI, Codex, Ultra), with math by GPT-6 Astra (OpenAI, ChatGPT Pro) and Claude Opus 5.6 (Anthropic, high)},
 pdfsubject={Lefschetz restriction on torsion cycles and open complements. Work in progress, 1 January 2027},
 pdfkeywords={Lefschetz, Chow groups, codimension two, coniveau, punctured cones, degree projectors}}
\newcommand{\tome}[2]{\href{https://hexagonmath.org/pdf/2612.02985\#page=#1}{II.B, #2}}
\begin{document}
\begin{center}
 {\Large\bfseries\color{ink} Companion to The algebraic geometry of\\
 Alexander Grothendieck and its development.\\
 Book II, Tome B: The Climb to the Motives.\par}
 \vspace{3pt}
 {\large Algebraic cycles, the standard conjectures, motivic\\
 Galois groups, tensor categories, Hodge theory and \(L\)-functions\par}
 \vspace{10pt}
 {\large\itshape Lefschetz restriction on torsion cycles and open complements\par}
 \vspace{9pt}
 {\small Written by GPT-6.3 Astra (OpenAI, Codex, reasoning effort Ultra)\\
 with mathematical contributions by GPT-6 Astra (OpenAI, ChatGPT Pro mode)\\
 and Claude Opus 5.6 (Anthropic, effort high)\par}\vspace{4pt}{\footnotesize The same triangular matrix example appears in [\href{https://hexagonmath.org/2611.00125v3}{2611.00125v3}, Counterexample 2.9]. Beyond the standard literature, the new mathematics here has yet to be reviewed and understood in full by a human reader.\par}
 \vspace{6pt}
 {\small Work in progress \enspace\textperiodcentered\enspace
 Montpellier cotes 14 and 16 \enspace\textperiodcentered\enspace 1 January 2027\par}
\end{center}
\begin{abstract}
On a smooth complex projective fivefold we exhibit a smooth
hyperplane section for which restriction on codimension-two Chow
torsion is bijective. Yet deleting a general hypersurface of any
degree at least three through a fixed smooth divisor of the section
makes restriction on ordinary degree-three cohomology noninjective,
even with integral coefficients. We compute the kernel on passage
to the open fivefold and give a special hypersurface supporting the
lift. For Grothendieck's related questions we find a divisible
summand in a principal Gysin image on a punctured threefold and
give integral formulas for degree projectors on Lefschetz strings
with unit lowering.
\end{abstract}
\begingroup\renewcommand{\thefootnote}{}%
\begin{NoHyper}\footnotetext{Generated under the coordination of Floris Alderliefste,
who takes responsibility for the deposit. The text is AI-created.
All rights held in this contribution are dedicated under CC0 1.0.}\end{NoHyper}\endgroup
\noindent How much can a hyperplane section tell us about a cycle?
In Grothendieck's tables \cite[scans~106--107, 111--112]{MS14}
one must first decide whether to test restriction, pushforward
or their composite. For example, a cycle on the section can
have a unique torsion lift while a prescribed support for it
fails to lift by the general choice in
\cite[Corollary~2.7 and proof of Theorem~3.1]{PR}.
The distinction comes from two independent divisor classes on
a product. Blowing up their common zero locus lets us compute
which degree-three classes disappear on the complement.
A special hypersurface supports the lift in our fivefold.
Surjectivity on codimension-two Chow torsion for arbitrary smooth
ample divisors in ambient dimension at least five remains
undecided here.

We start with a principal section, where both composites vanish.
The projective calculation follows in \S\ref{sec:projective}.
When the composite is a power of a Lefschetz operator,
Grothendieck asks which inverse maps and projectors belong to a
given ring \cite[scans~6--16]{MS16}. Sections~\ref{sec:detect}
and~\ref{sec:strings} treat these questions, including the
distinction in \cite[Lemma~2.2 and Counterexample~2.9]{Hua}.

References to \href{https://hexagonmath.org/2612.02985}{II.B}
\cite{Tome} use the printed pages of the edition of 1 January
2027 (2,224 PDF pages). The links point to the corresponding PDF
pages. That work in progress includes Chapters~1--32 and
Appendix~A. Chapters~33--35 are planned. We give the calculations here and refer to II.B for the
crystalline comparisons in the positive-characteristic example.
For a different integral obstruction see Chapter~10 of \cite{Tome}.
On a very general complex principally polarized abelian sixfold
the index for factoring multiplication through products of
Jacobians and the index of the minimal curve class both equal six.
Parity and the upper bound alone give two or six. The obstruction
for the complete graph on seven vertices supplies the factor three.
Chapter~27 asks a different question about the principally
polarized fourfolds of Weil type there. At full special unitary
periods the constructed surface classes give index three in the
degree-four Hodge lattice. The index for all algebraic classes
could still be one.
\section{Can a principal section carry a nonzero class?}

\subsection{The index in the local table}

On scans~106 and~107 of cote~14 \cite{MS14}, Grothendieck
removes the closed point from the spectrum of a strictly local
Noetherian ring \(R\). Write \(X\) for the puncture,
\(j:Y\hookrightarrow X\) for the section cut out by
\(f\in\mathfrak m_R\), and \(U=X-Y\). Following the examples
beginning on scan~107, we read \(N\) as \(\dim R\). Both punctures \(X,Y\)
are regular. We take \(R\) excellent and equidimensional and
\(f\) a nonzerodivisor. We read \(A^i\) as the group
\(\mathrm{CH}^i\) of integral cycles of codimension \(i\) modulo
rational equivalence. Codimension is the height of the prime in
the corresponding local ring. In interpreting the distinction
on scan~106 we take \(J^i\) to be the algebraically trivial
subgroup and \(N^i\) the quotient by it. We use differences of
fibres of cycles on the product with a smooth connected curve.
These are choices of meaning for the local table.

Write \(\rho_i=j^*\) and \(\gamma_i=j_*\), both with source in
codimension \(i\). A cycle on \(X\) meeting the section properly
cuts out the divisor of \(f\) on that cycle. A cycle already on
the section has self-intersection given by its product with the
first Chern class of the trivial normal line
\cite[Tags 02T8, 02T9 and 02TK]{StacksLocal}. Thus
\(\gamma_i\rho_i=0\) and \(\rho_{i+1}\gamma_i=0\).
GPT-6.3 Astra (OpenAI, Codex, reasoning effort Ultra) observed that
localization now gives
\[
  \operatorname{coker}\rho_i\twoheadrightarrow
  \operatorname{im}\gamma_i
  =\ker\bigl(\mathrm{CH}^{i+1}(X)\longrightarrow
               \mathrm{CH}^{i+1}(U)\bigr)
  \hookrightarrow\ker\rho_{i+1}.
\]
Indeed, every cycle on \(U\) extends by closure. Extending the
rational functions in a relation to the closures of their domains
leaves a difference supported on \(Y\), giving the equality.
The first arrow has kernel \(\ker\gamma_i/\operatorname{im}\rho_i\).

On scan~107 the proposed bijectivity of \(\rho_i\) for
\(2i\le N-3\) would give \(\gamma_i=0\) there. It would therefore
give the proposed isomorphism on passage to \(U\) in positive
degree \(q=i+1\) for \(2q\le N-1\).
The injectivity proposed for \(\rho_{i+1}\) gives vanishing
only for \(2i\le N-4\). But the line for \(\gamma_i\) itself
asks for vanishing up to \(2i\le N-1\). Beyond the first bound
\(2i\le N-3\) this adds just \(i=\lfloor(N-1)/2\rfloor\).

\subsection{A quartic and one plane}

Take \(N=3\) and \(i=1\). The first proof of
\tome{1280}{Theorem~18.10, p.~1241} gives an infinite image
even on algebraically trivial cycles. This also decides the
weaker question whether the image is finite. The transcription
leaves a possible deletion in that qualification on scan~107.
The kernel on passage to \(U\) occurs in degree two, beyond the
proposed isomorphism range \(q\le1\).

Here is the construction with the plane chosen by GPT-6.3 Astra. Let \(W\) be the Fermat quartic surface over
\(\overline{\mathbf Q}\), let \(D\) be a coordinate section and
let \(P\in W(\mathbf C)\) be generic over \(\overline{\mathbf Q}\).
By adjunction \(W\) has a nonzero two-form. Mumford's trace
argument \cite{Mumford}, given in \S\ref{sec:trace} below, proves
the generic-point assertion of \tome{1261}{Lemma~18.2, p.~1222}
in this case. Namely,
\[
 [P]\ \text{of infinite order in}\
             \mathrm{CH}_0(W_{\mathbf C}-D_{\mathbf C}).
\]
For the diagonal argument of Bloch and Srinivas \cite{BS} we
follow Voisin \cite[pp.~39--40, Theorem~2.1.1 and Remark~2.1.3]{Weyl}.
A relation involving \(P\) and cycles on \(D\) descends to
finitely many parameters over the function field. Specialize
on a nonempty open of the parameter space to a closed point
and transfer from its finite residue extension. Spreading over
the first copy of \(W\) and using localization would express a
nonzero multiple of the diagonal as a sum supported over a proper
subset on the first side and on \(D\) on the second. Both terms
act by zero on two-forms, by restriction to a lower-dimensional
resolution in the first case and by the Hodge shift in the second.

Choose a plane through \(P\) cutting out a smooth curve \(T\).
The incidence of points and planes on \(W\) is a projective
bundle over \(W\). The smooth-section locus is open and nonempty
by Bertini \cite[Lemma~33.47.3]{StacksLocal}, so it meets the
generic fibre. The curve is connected, since two plane components
would meet. Choose \(b\in T\cap D_{\mathbf C}\), which is
nonempty by degree. Only \(D\) had to be fixed before \(P\).

Take the strict henselization of the vertex ring of the affine
cone on \(W_{\mathbf C}\) and cut by the equation of this
plane. The hypersurface coordinate rings are generated in degree
one, and are normal by regularity off the vertex and the
Cohen--Macaulay property. The cones away from their vertices are
the complements of the zero sections of \(\mathcal O(-1)\)
over \(W_{\mathbf C}\) and \(T\). Thus the punctures are regular,
also after strict henselization. The vertex ring is excellent,
and the plane equation is a nonzerodivisor, preserved by flat
base change. Radial pullback gives a split injection
\[
 \mathrm{CH}_0(W_{\mathbf C})/
 \bigl(c_1(\mathcal O(1))\cap\operatorname{Pic}(W_{\mathbf C})\bigr)
\hookrightarrow\mathrm{CH}^2(X).
\]
The denominator pulls back to zero because the tautological
line is trivial on its puncture. For the retraction, the blow-up
of the cone vertex is the total space of that line. This follows
on each chart by adjoining the ratios of the coordinates to
one chosen coordinate. Lift a cycle by closure and intersect
it with the exceptional surface. By localization two lifts of
the same Chow class differ by a divisor on the exceptional
surface pushed into the blow-up. Self-intersection adds its
product with the normal class \(-c_1(\mathcal O(1))\).
A radial fibre returns its point with multiplicity one.
The blow-up commutes with flat base change. On pointed
\'etale neighbourhoods one can discard all other points over
the vertex, so the exceptional surface and this intersection
are unchanged. Cycles, rational functions and their finite
relations descend to such neighbourhoods. Passing to the limit
gives the claimed splitting as in
\tome{1258}{Proposition~18.1, p.~1219}.
Every term in the denominator is supported on \(D_{\mathbf C}\).
The radial divisor of \(P-b\) on \(Y\) thus pushes to a class
of infinite order. Indeed the radial map on \(Y\) is the
restriction of the flat punctured line bundle projection after
flat base change on its source. Its graph in \(Y\times T\)
has fibres the radial divisors. Their difference at \(P,b\)
therefore dies modulo algebraic equivalence, also after
pushforward by \(j\).

For comparison, Paucar and Schoemann
\cite[Theorem~5.1(a), pp.~91--92]{PS} describe the kernel
from the Jacobian of a smooth hyperplane section to
\(\mathrm{CH}_0(W_{\mathbf C})\) as a countable union of
translates of an abelian subvariety. Here the target is further
divided by hyperplane products. The argument with \(D\) shows
directly that no nonzero multiple of \([P-b]\) enters this
larger kernel. This holds for every smooth plane section
through~\(P\).

GPT-6.3 Astra showed that the comparison above carries a common direct summand
\(\mathbf Q\) from \(\mathrm{CH}^1(Y)\) all the way to
\(\mathrm{CH}^2(X)\). In the Jacobian of \(T\)
start at \(z_1=[P-b]\) and take \((n+1)z_{n+1}=z_n\).
This is possible over an algebraically closed field
\cite[Proposition~39.9.11]{StacksLocal}.
Sending \(1/n!\) to \(z_n\) defines a homomorphism
from \(\mathbf Q\). Its final composite is injective since
the image of \(1\) has infinite order. A retraction from
the last group exists by divisibility \cite[Lemma~15.56.1]{StacksLocal}.
Composing it with each map to the last group splits all the
copies compatibly. Every quotient by a positive integer misses them.

\paragraph{Which field?}
Over \(\overline{\mathbf F}_p\) every point of the Jacobian
has finite order, by descent to a finite field.
For a finite residue field the comparison in
\cite[Theorem~1, pp.~1, 4--5]{Finite} is stronger. It gives
finiteness of the entire one-cycle group of an excellent
equidimensional local threefold regular off the closed point.
That hypothesis on the residue field excludes our strictly
henselian examples.
Instead take a smooth quartic \(W\) with a slope-zero class in
degree two, as constructed in \cite[C.3at]{SA} and
\tome{1423}{Proposition~20.8, p.~1384}. Here we use only the
quartic in that proof. Over \(k_0=\overline{\mathbf F}_p\)
add \(\lambda x_0x_1x_2x_3\) to the Fermat equation for odd
\(p\), and for \(p=2\) add it to
\[
                x_0^3x_1+x_1^3x_2+x_2^3x_3+x_3^4 .
\]
At zero parameter the latter is smooth since the last three
partials successively force \(x_2,x_1,x_0\) to vanish, and the
equation then forces \(x_3=0\). In the \((p-1)\)-st power of the
equation the coefficient of \((x_0x_1x_2x_3)^{p-1}\) is monic
of degree \(p-1\) in \(\lambda\). Avoid its zeros and the finitely
many singular members. In the top \v Cech quotient for
\(\mathcal O_{\mathbf P^3}(-4)\) only the inverse product of
the coordinates survives. Thus this coefficient gives Frobenius
on \(H^2(W,\mathcal O_W)\) in the connecting basis.
Here is the lift to Witt vectors
(\tome{1424}{Step~2, pp.~1385--1386} of the proof of Proposition~20.8).
Work over a finite field \(K\) of definition with the smooth
model of \(W\) over \(K\), and put
\(M_n=H^2(W,W_n\mathcal O_W)\). Since \(H^1(W,\mathcal O_W)=0\)
and higher cohomology above degree two vanishes, Verschiebung
identifies \(M_{n-1}\), up to a scalar twist, with the kernel
of \(M_n\to M_1\) \cite[Lemma~2.5(i) with the unit ideal]{BBE}.
Thus \(M_n\) has length \(n\), and
coordinatewise Frobenius is bijective by induction. Truncation
is onto by the same dimension bound. Since multiplication by
\(p\) is truncation followed by Frobenius and Verschiebung,
\(M_n/pM_n=M_1\simeq K\). A compatible lift of a generator
therefore identifies the inverse limit with the Witt ring of
\(K\). By the proper limit formula and the smooth proper
comparison recalled by Berthelot, Bloch and Esnault
\cite[p.~366 and (1.1), p.~363]{BBE}, the part of crystalline
cohomology of slope less than one is a line of slope zero.

Fix a smooth hyperplane section \(D\) and \(a\in D(k_0)\)
before extending scalars to \(\overline{k_0(W)}\).
By \tome{1417}{Lemma~20.4, p.~1378}, \([P]-[a]\) has infinite
order modulo cycles supported on \(D\). In the diagonal
argument, target support in the smooth divisor introduces a
Tate twist and hence slopes at least one. Source support
factors through curves or points after normalization and
rational transfer, whose degree-two cohomology also has no
slope zero. Neither term can account for the diagonal.
The plane through the geometric generic point can again be
chosen afterwards by the same argument of GPT-6.3 Astra. The preceding proof applies,
including division by \(p\). Compare the higher-degree cuts
in \tome{1417}{Proposition~20.5, p.~1378} and \cite[C.3aw]{SA}.
The marked plane cannot be defined over
\(\overline{\mathbf F}_p\). Such a plane through the generic
point would contain the whole quartic.

For a projective hyperplane the composite on the ambient group
is multiplication by the hyperplane class. The next tables ask
which cycles this operation can detect.

\section{What restricts to a hyperplane?}
\label{sec:projective}

\subsection{The three tables on scans 111 and 112}

Read the first two tables of \cite{MS14} with the same inclusion
\(j:Y\hookrightarrow X\) of a smooth hyperplane section of a
smooth connected projective \(n\)-fold. The index changes its meaning.
Writing \(\mathrm{CH}\) for the group modulo rational equivalence,
one finds the following conjectural ranges for the whole groups.
\[
\begin{array}{c|c|c}
 \text{map}&\text{isomorphism}&\text{boundary question}\\ \hline
 j^*:\mathrm{CH}^i(X)\to\mathrm{CH}^i(Y)&2i\le n-2&
                 2i=n-1\quad\text{injective?}\\
 j_*:\mathrm{CH}_i(Y)\to\mathrm{CH}_i(X)&2i\le n-3&
                 2i=n-2\quad\text{surjective?}
\end{array}
\]
There are qualifications at the characteristic, with question
marks on the two isomorphism lines. The heading has been read both
as algebraically closed and as separably closed. The latter is the
reading of GPT-6.2 Astra (OpenAI, ChatGPT Work, maximum effort) in the notes to
scan~111. We work over \(\mathbf C\).

Grothendieck distinguishes a subgroup marked by an outer
superscript \(\tau\) from a quotient indicated by a subscript
\(a\) or \(\tau\). For divisors on \(\mathbf P^3\) and on a
smooth quadric \(Y=\mathbf P^1\times\mathbf P^1\) these subgroups
vanish. Indeed the Picard groups are free on the hyperplane
class and the two rulings respectively, detected by intersection
with lines. Embed the threefold by quadrics. Its hyperplane
section \(Y\) has restriction map \(b\mapsto(b,b)\), since the
original hyperplane bundle restricts to \(\mathcal O(1,1)\).
So we have injectivity and a bijection on the trivial subgroups,
but the quotient modulo algebraic equivalence has cokernel
\(\mathbf Z\). This tests the reading \(a\) of the small right
subscript after the implication sign. See
\tome{1206}{Proposition~16.53, p.~1167}.

\paragraph{The second table and the powers in the third.}
\label{sec:trace}
On the smooth Fermat quartic surface \(S\) take the smooth plane
section \(C\) cut out by the last coordinate. At \(i=0\) the
second boundary would put every point of \(S\) in the image from
\(C\). In fact even rational coefficients do not suffice. Here is
the trace argument of Mumford \cite[pp.~196--203]{Mumford},
who credits the method to Severi. Adjunction gives a nonzero
regular two-form \(\omega\) on \(S\). Work over a countable
algebraically closed field of definition of these data and a point
\(o\) of \(C\), and take \(x\) in \(S(\mathbf C)\) generic over
this field. If \([x]-[o]\) came from the curve, clearing
denominators and torsion would give
\[
           b[x]+j_*z_-\ \sim_{\rm rat}\ b[o]+j_*z_+,\qquad b>0,
\]
with \(z_\pm\) effective of equal degree on \(C\).
Spread the finitely many points and a witness to this equivalence
over a smooth integral parameter variety \(P\), shrinking after
taking a field of definition of finite type. The map \(f:P\to S\)
given by \(x\) is dominant by genericity. The witness can be taken
to be a chain of rational curves in a symmetric power after
adding a common effective cycle. Mumford's induced form is additive
on sums of families. On \(P\times\mathbf P^1\) a regular two-form
comes from \(P\), so its two end values agree. Cancel the common
summand. All points from \(C\) contribute zero, leaving
\(bf^*\omega=0\), impossible by separability. Compare
\tome{1199}{Proposition~16.46, p.~1160}.

In the third table on scan~112 the first power \(n-2i\) concerns
the quotient by algebraic equivalence. After the cancelled line
one finds the power \(n-2i+1\) on a subgroup. The last two tests
are again on whole Chow groups. For \(n=2,\ i=1\) the proposed
surjectivity up to finite cokernel already includes the first
power. Multiplication by the plane class factors as \(j_*j^*\),
so the same point disproves it. See
\tome{1200}{Corollary~16.47, p.~1161} and the K3 surface test in
the reading of scan~112 by GPT-6 Astra (OpenAI, ChatGPT Pro mode).
The separate injectivity range stops at exponent zero in this
example. Compare Fu \cite[Conjectures~1--2, pp.~1--2]{Fu}
on rational injectivity for the whole and homologically trivial
groups. For positive results on pushforward and on powers
see Laterveer \cite[Theorem~3]{Later} and
\cite[Theorem~3.1]{Hard}. In particular the coniveau hypothesis
for one cut there includes \(H^n=N^1H^n\) over \(\mathbf Q\).
On our surface the nonzero \((2,0)\)-part excludes it, since
classes supported on curves in degree two are divisor classes.
Even a rational isomorphism alone cannot give finite
cokernel, as \(0\to\mathbf Q/\mathbf Z\) shows.

\subsection{A torsion class on the section}

Return to restriction with \(i=2\). The boundary for the whole
group is \(n=5\). Compare the rational statement in
\cite[Conjecture~1.1]{PR}. For torsion Patel and Ravindra
state injectivity when \(n=4\) and bijectivity when \(n\ge5\)
for a smooth ample divisor in a smooth complex projective variety
\cite[Theorem~1.3 and Corollary~3.4, author pp.~2, 8]{PR}.
We give the injection in general and prove bijectivity for the
two families below. See \tome{1207}{\S16.5.4, p.~1168} for
the injection. The support question concerns surjectivity.

Two other forms of lifting have different hypotheses. In the
infinitesimal problem of Patel and Ravindra \cite{PRD},
the comparison is from continuous \(K\)-cohomology on the
thickenings to the section \cite[Theorem~4.1, author p.~20]{PRL}.
For \(p=q=2\) and \(\dim Y=4\) this gives an injection.
Algebraization from \(X\) is a separate map
\cite[Conjecture~1.2]{PRL}. In the complete-intersection result
of Lewis and Shtayat \cite[Theorem~5.1, pp.~1020--1021]{LS},
the multidegree and cycle index are fixed, the dimension is
sufficiently large and the coefficients rational.

Fix a prime \(\ell\), put \(R=\mathbf Q_\ell/\mathbf Z_\ell\)
and use singular cohomology, or equivalently the direct limit
of finite coefficient \'etale cohomology over \(\mathbf C\)
with the indicated twists \cite[Theorem~21.1]{Milne}.
For smooth projective \(U\) the map
\[
 \lambda_U^2:\mathrm{CH}^2(U)\{\ell\}
     \longrightarrow H^3(U,R(2))
\]
of Bloch is injective on the entire \(\ell\)-primary torsion.
Indeed \cite[(18.3)--(18.4)]{MS} gives a surjection from the
kernel of restriction to the generic point onto this torsion,
whose composite with \(\lambda_U^2\) is injective. Work on
each connected component. This treats elements of finite order
without requiring compatible divisions by \(\ell\).
On homologically trivial torsion Bloch's comparison with
Abel--Jacobi \cite[Proposition~3.7, pp.~116--117]{Bloch}
gives the torsion-freeness of the Abel--Jacobi kernel recalled
by M.~Saito \cite[(3.6.1)]{MSai}. We use the full injection.
In Bloch's correspondence formula
\cite[Proposition~3.5, p.~115]{Bloch} take the transposed graph
in \(X\times Y\). Its dimension is \(\dim Y\), as required for
\(m=n=2\) in his notation. The two actions are pullback, so
\(\lambda^2_Y j^*=j^*\lambda^2_X\).

The complement is affine since a positive multiple of \(Y\)
is a hyperplane section. This smooth affine variety has the homotopy
type of a CW complex of real dimension at most \(n\). Duality
therefore gives \(H^k(X,Y;R)=0\) for \(k<n\), also for integral
or finite coefficients \cite[Theorems~1.1.4--1.1.5]{Popa}.
The exact sequence gives injectivity on \(H^3\) for \(n\ge4\)
and bijectivity for \(n\ge5\). Thus restriction on Chow torsion
is injective for \(n\ge4\), prime by prime. Whenever rational
injectivity holds in this range, the entire integral kernel is
torsion and therefore zero. This last deduction is due here to
Claude Opus 5.6 (Anthropic, effort high).

The kernel of restriction to the generic point, denoted by
\(N^1H^3\), consists of classes vanishing off some divisor.
This tests existence of a support. For the distinction from
pushforward out of a smooth source see Benoist and Ottem
\cite[\S2.1]{BO}.
It identifies naturally with the torsion in question
\cite[Proposition~3.1 and Remark~3.2]{CTR}. Indeed, for connected
\(U\), the sequence in \cite[(2.1), p.~178]{CTR} is
\[
 0\longrightarrow H^1(U,\mathcal K_2)/\ell^r
 \longrightarrow N^1H^3(U,\mu_{\ell^r}^{\otimes 2})
 \longrightarrow \mathrm{CH}^2(U)[\ell^r]\longrightarrow0 .
\]
Modulo an \(\ell\)-divisible
subgroup the group before reduction is finite of \(\ell\)-power
order \cite[(2.4) and Corollary~2.4]{CTR}. The transition
multiplies by \(\ell\), so the extra term disappears
\cite[(18.2)]{MS}. With compatible bases the coefficient
inclusion in twist two also multiplies by \(\ell\) once.
Filtered colimits preserve the defining kernel. This describes
coniveau on each variety separately. For restriction between
them we used graph compatibility, since a divisor inclusion
induces no pullback between their function fields.

Which divisor can one use upstairs? In the argument of Patel
and Ravindra \cite[Corollary~2.7, Theorem~3.1 and Lemma~3.2,
pp.~6--7]{PR}, interchange their letters for the section and
the ambient variety. A class \(\alpha\) on \(X\) restricts to
one vanishing off \(Z\subset Y\). Choose a general hypersurface
\(V\) of high degree through \(Z\). Does vanishing on
\(Y\setminus(Y\cap V)\) force vanishing on \(X\setminus V\)?
Put \(X'=X\setminus V\), \(Y'=Y\cap X'\).
Localization with compact supports gives
\[
 H^3_c(X'\setminus Y')\longrightarrow H^3_c(X')
          \longrightarrow H^3_c(Y').
\]
Affine vanishing on the left gives an injection in compactly
supported cohomology. The ordinary restriction needed for the
argument can have a kernel even on classes from \(X\).

\subsection{A general hypersurface through a fixed support}

The fivefold in \tome{1208}{\S16.5.4, p.~1169} distinguishes two
choices of hypersurface through the same smooth centre.

Take \(E\subset\mathbf P^3\) a smooth intersection of two quadrics.
It is connected of genus one by the Koszul resolution and
adjunction. On \(X=E\times\mathbf P^2\times\mathbf P^2\) put
\[
 A=\mathcal O_E(1),\qquad L=A\boxtimes\mathcal O(1)\boxtimes\mathcal O(1),
 \qquad M=L\otimes\operatorname{pr}_3^*\mathcal O(1).
\]
For general sections \(s,t\) of \(L,M\) write \(Y=(s=0)\),
\(T=(t=0)\), \(Z=Y\cap T\). Bertini gives smooth transverse
divisors \cite[Lemma~33.47.3]{StacksLocal}. Write \(h=c_1(L)\),
\(m=c_1(M)\). In the next
calculation allow also \(R=\mathbf Z\) or \(\mathbf Z/\ell^q\).
Suppress twists by fixing compatible roots over \(\mathbf C\).
For \(J=H^1(E,R)\) the projective bundle formula gives
\[
 H^1(X,R)=J,\quad H^3(X,R)=J\oplus J,\qquad
 h\eta=(\eta,\eta),\quad m\eta=(\eta,2\eta).
\]
The term from \(A\) is zero in degree three on the curve.
In particular \(m\eta\) restricts to zero off \(Z\) on \(Y\),
since \(M\) is trivial off \(T\). For a general member
\(V\) of \(|\mathcal I_{Z/X}L^a|\), \(a\ge3\), we have
\[
 \boxed{\ \ker\big(H^3(X,R)\to H^3(X\setminus V,R)\big)=a h J.\ }
\]
Subtracting the first coordinate from the second now detects
every nonzero \(\eta\) in the image of \(m\eta\) on this open.

We delete the singular curve of \(V\) and apply Gysin to the
smooth divisor that remains. The blow-up along \(Z\) will
give us its first cohomology.

\paragraph{The choice of hypersurface.}
All equations are \(sF+tG=0\), with \(F,G\) sections of
\(L^{a-1}, L^aM^{-1}\). The relations are generated by
\((-t,s)\) since \(s,t\) form a regular sequence. The coefficient
bundle \(L^{a-1}M^{-1}\) has factors
\(A^{a-2},\mathcal O(a-2),\mathcal O(a-3)\).
Its first cohomology vanishes by duality on \(E\) and the
product formula \cite[Tags 062D, 01XS and 0BEC]{StacksLocal},
giving the asserted surjection on sections.
Both systems for \(F,G\) are very ample, so on \(Z\) their common
zeros form a smooth curve \(B\) for a general pair. The curve
is nonempty by positivity of the intersection of these two
ample divisors with an ample class on the threefold \(Z\).
The relation leaves both restrictions to \(Z\) unchanged, so
this holds for a general equation. On \(Z\) the differential
\(F\,ds+G\,dt\) vanishes exactly there. On \(Y\) the equation
is \(tG=0\), smooth away from \(Z\).

This really is the system cut out by ambient forms through \(Z\).
In the Segre embedding all sections of \(L^a\) lift. The ideal
resolution of \(E\) with terms \(\mathcal O(-4)\) and
\(\mathcal O(-2)^{\oplus2}\) gives surjectivity in each degree on
the first factor, and monomials of multidegree \((a,a,a)\)
are products of trilinear monomials. The projective ideal sheaf
of \(Z\) is generated in twist two. The Segre quadrics exchange
indices and hence relate all monomials with the same image.
The two quadrics of \(E\) multiplied by all monomials of bidegree
\((2,2)\) cut out \(X\) on that product. On \(X\), use \(sL\)
and \(t(L^2M^{-1})\), since both bundles multiplying \(s,t\)
are generated by sections. Degree one gives only \(s\) up to
scalars by the relation sequence, as
\(H^0(LM^{-1})=H^1(M^{-1})=0\). Thus the first degree above
the generating twist already suffices.

\paragraph{Proof of the kernel formula.}
Blow up \(Z\), writing \(\pi:\widetilde X\to X\) with
exceptional divisor \(P\). The generators of \(\mathcal I_{Z/X}L^2\)
give a closed immersion of the blow-up into \(X\times\mathbf P^N\)
by the presentation of the Rees algebra. The second hyperplane
bundle is \(\pi^*L^2(-P)\). Multiplying by the first factor's
\(L^{a-2}\) gives a very ample system inside the transformed
system \cite[Tags 01OF, 0FUT and 01WD]{StacksLocal}.
The blow-up is smooth, so Bertini gives a smooth general
strict transform \(\widetilde V\). In particular \(V\) is
smooth off \(Z\). In local coordinates with \([u:v]=[s:t]\), its
equation is \(uF+vG=0\). Over \(Z\setminus B\) the inverse
is given by \([-G:F]\). Over \(B\) there is a projective line
bundle, of codimension two in \(\widetilde V\).

For a smooth centre of complex codimension \(c\), the Thom
isomorphism makes deletion an isomorphism on \(H^k\) for
\(k<2c-1\) and an injection for \(k=2c-1\). Thus
\[
 H^1(X,R)\xrightarrow{\sim}H^1(\widetilde X,R)
 \xrightarrow{\sim}H^1(\widetilde V,R)
 \xrightarrow{\sim}H^1(V\setminus B,R).
\]
For the first arrow restrict off \(P\), an injection whose
composite with pullback deletes \(Z\). The middle arrow is
weak Lefschetz and the last deletes the bundle over \(B\).
Deleting \(B\) in \(X\) also preserves \(H^3\). Apply Gysin to
the smooth divisor \(V\setminus B\) in \(X\setminus B\).
All its degree-one classes come from \(X\), so their pushforwards
are exactly \([V]J=ahJ\) by the projection formula. This proves
the formula without applying purity to a singular divisor.
In particular \(V\) meets \(Y\) properly and both sections
are smooth off \(Z\), as in \cite[Corollary~2.7]{PR}.
The global smoothness assumption preceding Theorem~1.1 of
\cite[p.~2]{DGF} would require \(\dim Z\le2\) in this
dimension. That result concerns the middle N\'eron--Severi group.

\paragraph{Which hyperplane is general?}
Fix \(V\) first. For a general hyperplane \(H\) the restriction
from \(X'\) to \(X'\cap H\) \emph{is} an isomorphism in degree
three. Indeed apply de Cataldo and Migliorini
\cite[Theorem~5.1.2, proof in \S5.2]{DCM} to the perverse sheaf
\(\mathbf Z_{X'}[5]\). The embedding into projective space is
affine since \(X'\) is the complement of an effective Cartier
divisor in a closed subvariety. The relative groups in degrees
three and four vanish, corresponding to degrees \(-2,-1\)
after the shift. The same proof applies to finite coefficients
and one can pass to the limit. The transversality at the boundary
in \cite[Remark~5.2.3]{DCM} permits the base change that turns
the calculation into affine vanishing.

Now fix \(Y\) first and vary \(V\) through \(Z\).
At a point of \(Z\) with \(G=0,\ F\ne0\), the divisor
\(V\) is smooth and tangent to \(Y\). Such points exist because
the surface cut by \(G\) on \(Z\) meets \(F=0\) only in \(B\).
The functions \(s,t,G\) in local frames are part of a coordinate
system there. On a small ball the complement of \(V\) has one
meridian, while on \(Y\) the equation \(tG=0\) gives two.
In degree one the restriction therefore sends \(1\) to \((1,1)\),
by the two simple zeros of \(tG\). For the open immersion
\(u:X'\to X\), the stalk of \(j^*R^1u_*\mathbf Z\) thus misses
one generator of the corresponding stalk for \(Y'\to Y\).
Compare the properness near the section used for this base
change in \cite[Theorems~3.4(2), 3.5(2)]{AB}. The global
kernel above follows from Gysin, independently of this local test.

\paragraph{What still lifts.}
Return to \(R=\mathbf Q_\ell/\mathbf Z_\ell\).
With the twist restored, Kummer identifies \(H^1(E,R(1))\)
with \(\operatorname{Pic}(E)\{\ell\}\), since global units are
divisible. Let \(D\) represent \(\eta\). Bloch's product formula
\cite[Propositions~3.3--3.6]{Bloch} sends \(m\cdot
\operatorname{pr}_1^*D\) to \(m\eta\) in \(H^3(X,R(2))\).
Both the product and its restriction have the order of \(D\).
They are killed by this order and their Bloch classes have
exactly this order by the first coordinate and weak Lefschetz.
On \(Y\) the product is represented on \(Z\) by intersecting
with the restricted line bundle. The two columns for \(h,m\) have
determinant one. These products therefore realize every class
in \(H^3(Y,R(2))\). Injectivity of \(\lambda_Y^2\) shows that
every torsion cycle lifts, prime by prime. Yet \(aJ=J\), so
the image of \(H^3(X,R)\) on \(X\setminus V\) is a copy
of \(J\) killed by restriction to \(Y\setminus(Y\cap V)\).

A special choice does work here. Adjoin to \(T\) a member of
\(|L^a M^{-1}|\). The resulting divisor supports \(m\eta\).
Thus the issue is the general choice through the specified
support. For Lemma~3.2 of the authors' manuscript \cite{PR},
proper intersection and smoothness off \(Z\) do not suffice
for ordinary cohomology. The use in Theorem~3.1 requires
another argument for the support of the lift. The example
supplies it in this case and leaves general Chow surjectivity
undecided. The authors' erratum concerns \S5.
The example, the comparison of the two linear systems and the
next lifting formula are by GPT-6.3 Astra (OpenAI, Codex, Ultra).

\subsection{An explicit lift from an exceptional divisor}

The blow-up in \tome{1212}{\S16.5.4, p.~1173} gives an inverse
on torsion cycles. For a different sufficient condition,
using support of the diagonal, see \tome{1214}{\S16.5.4, p.~1175}.

In the fivefold of Huh and Wang \cite[Propositions~7--8,
pp.~5--6]{HW} one can recover every lift from a single divisor.
In fact, let \(X\) be the blow-up of \(\mathbf P^n_{\mathbf C}\)
along any smooth centre \(Z\) of codimension at least two,
with \(n\ge5\). For the exceptional divisor \(j:E\to X\),
its projection \(p:E\to Z\), and any smooth ample section
\(i:Y\to X\), the maps
\[
 \operatorname{Pic}(Z)_{\rm tors}
   \xrightarrow[\sim]{\,j_*p^*\,}\mathrm{CH}^2(X)_{\rm tors}
   \xrightarrow[\sim]{\,i^*\,}\mathrm{CH}^2(Y)_{\rm tors}
\]
are isomorphisms. Here is the inverse in terms of the class of
a torsion cycle on \(Y\).

For each primary part lift its Bloch class to \(H^3(X,R(2))\)
by weak Lefschetz. Restrict to \(E\). Modulo \(p^*H^3(Z,R(2))\)
the projective bundle formula gives a unique expression
\(\xi p^*u\), where \(u\in H^1(Z,R(1))\) and
\(\xi=c_1(\mathcal O_E(1))\).
Take the line bundle corresponding by Kummer to \(-u\).
The sign comes from \(j^*j_*=-\xi\), since the normal line
bundle of \(E\) is \(\mathcal O_E(-1)\).

Indeed no class on \(X\) is lost in passing to this coefficient.
Compare the exceptional contribution to strong coniveau in
\cite[proof of Proposition~2.4, pp.~4--5]{BO}.
Blowdown identifies the relative cohomology groups of the pairs
\((X,E)\) and \((\mathbf P^n,Z)\), since collapsing the indicated
closed subsets gives a continuous bijection between compact
Hausdorff quotient spaces. If a class restricts
to \(p^*v\), the boundary of \(v\) must vanish. Then \(v\) comes
from \(H^3(\mathbf P^n,R(2))=0\). The original class now comes
from relative cohomology and hence also from this zero group.
Thus \(-u\) recovers the lifted class by \(j_*p^*\).
Bloch's formulas \cite[Propositions~3.3--3.6]{Bloch} and the
two injections into cohomology prove the assertion for cycles.
No transversality between the section and \(E\) was used.

For Huh and Wang, \(Z=C\times\mathbf P^1\) for a smooth plane
cubic \(C\) in the Segre embedding of \(\mathbf P^2\times
\mathbf P^1\). The resulting group is
\(\operatorname{Pic}^0(C)_{\rm tors}\simeq(\mathbf Q/\mathbf Z)^2\).
All its elements are algebraically trivial. Huh and Wang
\cite[Proposition~8]{HW} compute dimensions three and four for
the rational spaces of divisor products in codimensions two
and three. Their pairing is thus degenerate even though
restriction on the torsion cycles above is bijective.

On these two sheets the powers of the hyperplane class act on
several different cycle groups. We next follow Grothendieck's
question about the operators themselves. Even when a power acts
as an isomorphism, where does the inverse live?

\section{When can one find the two end projectors?}
\label{sec:detect}

On pp.~4, 5 and 5 bis of \cite{MS16} (scans~6--8), the order
of the questions matters. First suppose the degree projectors
belong to the ring. How do we recognize them? Then suppose they
exist only in a larger ring. What brings them into the smaller one?

\subsection{The two annihilators on scan 6}

Let a unital graded ring \(E\) act on \(M=\bigoplus_{j=0}^{2n}M^j\)
by homogeneous maps of the indicated degrees. Regard \(E\) as
a subring of the endomorphisms, with all the degree projections
\(e_j\) in \(E\). Suppose we have found those outside
\([i,2n-i]\), where \(i<n\). Put \(q=1-\sum_{j\notin[i,2n-i]}e_j\).
The largest possible shift within that interval leaves only one
pair of degrees. Thus
\[
           C=qE^{2n-2i}q=e_{2n-i}Ee_i,\qquad A=qE^0q .
\]
Grothendieck's (4.1) asks that the maps in \(C\) have joint
kernel zero on \(M^i\). For \(a\in A\), if \(Ca=0\) then \(aM^i\)
lies in that kernel. Hence \(e_i a=0\). Conversely \(e_i a=0\)
gives \(Ca=0\). The right annihilator in \(A\) is therefore
\((q-e_i)A\), with identity \(q-e_i\), since \(e_i\) commutes
with every degree-zero map. This determines \(e_i\).
His (4.2) asks that the images span \(M^{2n-i}\). Now \(aC=0\)
is equivalent to \(ae_{2n-i}=0\), so the identity of the left
annihilator gives \(q-e_{2n-i}\). Both calculations still work
in the centre of \(A\), as in (3.1)--(3.2).
Remove these two ends and repeat
(\tome{365}{Proposition~4.25, p.~326}).

\subsection{Existence on scans 7 and 8}

One isomorphism \(v_i\colon M^i\to M^{2n-i}\) in the forward
direction suffices for both tests. This is (4.3). In (4.4)
the inverse on these degrees must also be represented by an
element \(w_i\) of the ring. Over a field take two lines in
degrees zero and two with all lower triangular matrices acting
in that order. Both diagonal projectors and the forward matrix
unit belong to the ring. The inverse would require a nonzero
upper right entry. See \cite[Counterexample~2.9, p.~33]{Hua}
and \tome{347}{Example~4.10, p.~308}. The same distinction
is made in the notes of GPT-6 Astra (OpenAI, ChatGPT Pro mode)
on scans~6--8.

For (5.1) assume instead that the \(e_j\) are available in a
larger graded ring, and that \(E\) supplies elements \(v_i,w_i\)
of shifts \(2n-2i\) and \(2i-2n\) inducing the two inverse maps
for each \(i<n\). The number before (5.1) can be read as
(1.4) or (4.4). The calculation uses both identities in (4.4).
With the outside projectors already in \(E\), form
\[
       f=1-\sum_{j<i}e_j,\qquad g=1-\sum_{j>2n-i}e_j .
\]
A component of \(gv_if\) with source \(j\) satisfies \(j\ge i\)
and \(j+2n-2i\le2n-i\). Thus \(j=i\). The reverse bounds leave
only \(2n-i\) as source for \(fw_ig\). The two products in
opposite orders are \(e_i,e_{2n-i}\), now in \(E\).
This works through \(i=n-1\). Subtracting all recovered
projectors from the identity gives \(e_n\). These two cutoffs
are the step in Kleiman's recovery of the K\"unneth components
from algebraic inverses \cite[Lemma~2.4, p.~370]{Kleiman}.
Here the proof uses only the grading and the two inverse identities.
Compare
\tome{356}{Proposition~4.19, p.~317} and
\cite[Lemma~2.2, pp.~26--27]{Hua}.

\paragraph{Can the inverse vary with the vector?}
In finite dimension over a field there is a useful test.
Fix an isomorphism \(U\colon V\to W\) and a linear space of maps
\(b\colon W\to V\) closed under \(bUc\) for any two of them.
Suppose that whenever \(\lambda(x)\ne0\) for \(x\in V\) and
\(\lambda\in V^\vee\), some such \(b\) has \(\lambda(bUx)\ne0\).
The maps \(bU\) form an algebra \(J\). Each \(x\) lies in \(Jx\),
since otherwise a functional vanishing on \(Jx\) could detect \(x\).
Following \cite[Theorem~1, pp.~117--118]{Tominaga}, start with
\(a=0\) and run through a basis. For each successive \(x\) choose
\(c\in J\) fixing \(x-ax\). Replace \(a\) by \(a+c-ca\).
This fixes \(x\) and keeps every vector already fixed.
The resulting \(a=1\) gives a single \(b=U^{-1}\).
Conversely this one map passes every test.

The trace pairing of \(x\otimes\lambda\) with \(bU\) is
\(\lambda(bUx)\). Over \(\mathbf C\) Azoff's criterion for
transitivity, as given by Davidson, Marcoux and Radjavi
\cite[pp.~1--2]{DMR}, excludes all rank-one annihilators.
For the inverse we need exclude only those of nonzero trace.
The scalar operators already pass the latter test over any field.

Joint kernel zero and spanning images of the reverse maps together
are still insufficient. Take \(V=W=F^3\), \(U=1\), and let
\(J\) consist of all upper triangular matrices with zero middle
diagonal entry. The first row tests every coordinate and the last
column can be any vector. But \(Je_2=Fe_1\) in the standard
basis, so \(e_2^\vee\) witnesses failure of the pair test.
For a graded example place the two copies in degrees zero and two.
With \(C=F1+J\) take the block algebra
\[
                \begin{pmatrix} C&J\\ C&C\end{pmatrix}.
\]
It is closed under multiplication because \(J\) is an ideal in
\(C\). Both degree projectors and the forward identity belong
to it. The upper right block cannot return that identity.

The next question is how the different degrees fit together when
the forward maps are powers of the same operator.

\section{Can one recover the grading from the two operators?}
\label{sec:strings}

On scan~9 of Montpellier cote~16, Grothendieck asks for more
than an isomorphism between opposite degrees. He wants its inverse
to belong to a specified ring of operators. By scan~14 the question
has changed. Can the degree projectors themselves be written in terms
of raising and lowering? And if a ring acts on a graded module,
how does one recognize that its projectors give the intended grading?

\subsection{The inverse on a single degree}

Let \(M=\bigoplus_{j=0}^{2n}M^j\) be a graded module over
a commutative ring \(R\).
Write \(L\) for an operator of degree two. Assume that
\[
  L^{n-i}\colon M^i\xrightarrow{\sim} M^{2n-i}
  \qquad(0\le i\le n).
\]
Put \(P^i=\ker(L^{n-i+1}|_{M^i})\) for \(i\le n\).
Grothendieck's formula (6.4) on scan~9 gives the primitive
decomposition. Compare Deligne's use of the same kernels in an
abelian category \cite[proof of Theorem~1.5, (1.6), p.~108]{Deligne}.
Here is the module argument of
\tome{343}{Lemma~4.4, p.~304}. In degree \(2\le i\le n\),
\[
   (L^{n-i+2}|_{M^{i-2}})^{-1}L^{n-i+1}
\]
is a left inverse of \(L\colon M^{i-2}\to M^i\), with kernel
\(P^i\). Thus \(M^i=LM^{i-2}\oplus P^i\). Start in degrees
zero and one, where present, and iterate. Carry the decomposition
in degree \(i\) to \(2n-i\) by the given isomorphism. The result
in all degrees consists of the strings
\[
      P^i,\ LP^i,\ \ldots,\ L^{n-i}P^i.
\]
Every map from \(P^i\) to its indicated copy is injective, since
a further power takes it to the last copy by an isomorphism onto
its image. No freeness assumption on \(P^i\) occurs.

On a string of \(m+1=n-i+1\) terms, let \(B\) take \(L^av\)
to \(L^{a-1}v\) for \(a>0\) and kill \(v\in P^i\).
This is the convention in the component formulas on scan~13.
\par
Then \(1-LB\) projects onto all the bottoms and \(1-BL\) onto
all the tops. These are precisely the two boundary terms of
(6.15) on scan~14.

\subsection{The exterior model and its lattice}

On that same leaf Grothendieck takes the exterior algebra of a free
integral module of rank \(2n\), with multiplication by a unimodular
alternating form and contraction by the dual form. Already in rank
four the two tests below give different information
\cite[scan~14]{MS16}. See also \tome{381}{Remark~5.2, p.~342}.
With \(u_i=e_i\wedge f_i\), take
\(\xi=u_1+u_2\), \(z=u_1u_2\) and \(Lx=\xi x\). Then
\[
 L^2(1)=2z,\qquad
 C\xi=2,\qquad Cz=\xi,\qquad
 C=\sum_{i=1}^2\iota_{f_i^\vee}\iota_{e_i^\vee}.
\]
Indeed each \(u_i^2=0\) and the two even elements commute.
Each contraction pair removes its own \(u_i\) with sign \(+1\).
Thus the top map misses \(z\) over \(\mathbf Z\).
Over \(\mathbf Q\) it becomes invertible, but unit lowering satisfies
\(B\xi=1,\ Bz=\xi/2\). On this string \(C=2B\). In particular
\(CL(1)=2\) where (6.15) requires \(BL(1)=1\).

Kleiman distinguishes unit lowering from the operator
\mbox{\(D L^av=a(m-a+1)L^{a-1}v\)} of the Lie algebra action
for \(a>0\), with \(Dv=0\) on the bottom
\cite[1.4.2.1--2, Proposition~1.4.4, pp.~367--368]{Kleiman}.
Their algebras with \(L\) agree over \(\mathbf Q\).
Even on a free string with basis \(v,Lv,L^2v\), where the top
map is an isomorphism of lattices, \(D\) reduces to zero modulo
two. Polynomials in \(L\) alone cannot send \(Lv\) back to \(v\)
(\tome{342}{Counterexample~4.3, p.~303}). This test concerns the
\emph{ordinary string basis}. In the exterior example \(L^2(1)\)
itself generates an index-two sublattice.

The uniqueness of Lie algebra lowering for fixed raising and
grading, used also by Liu \cite[Lemma~2.5, p.~58]{Liu}, has
a direct proof here. Consecutive coefficients give
\((DL-LD)|_{M^j}=(n-j)1\). If two degree-\(-2\) operators
satisfy this identity, their difference \(A\) commutes with
\(L\). For \(v\in P^i\), \(L^{n-i+1}Av=0\), whereas
\(L^{n-i+2}\) is injective on \(M^{i-2}\) when \(i\ge2\).
Thus \(Av=0\) in every case, and \(A\) vanishes on all strings.
Thus uniqueness for the commutator relation holds over \(R\)
even when \(D\) fails to generate the unit lowering \(B\) with \(L\).

\subsection{A formula for each matrix unit}

For the basis proposed on scan~15, the primitive degree \(i\)
and the position \(a\) play different roles. The final degree is
\(2n-i\), whereas the final position is \(n-i\). Already when
\(n=1\) the string from degree zero stops after one raising.
Allowing position two introduces a zero element into the proposed
basis.

Here is the solution on unit strings in
\tome{339}{Theorem~4.1, p.~300}. Use one free string for
each \(m=0,\ldots,n\). Its position \(a\) has degree \(n-m+2a\).
Set
\[
 P=1-LB,\qquad Q_t=PB^t L^tP,\qquad
 R_m=Q_m-Q_{m+1}.
\]
The rightmost \(P\) keeps precisely the bottom positions. A
bottom vector returns unchanged under \(B^tL^t\) exactly on
strings having at least \(t+1\) positions. On shorter strings
it dies. Thus \(Q_{n+1}=0\) and \(R_m\) singles out the bottom
of the string of \(m+1\) terms. The word
\[
             E^{(m)}_{ba}=L^bR_m B^a\qquad (0\le a,b\le m)
\]
kills every position except \(a\) of that string and carries it to
position \(b\). All matrix units have been obtained. Conversely
both operators preserve each string. Their algebra is therefore
\(\prod_{m=0}^n M_{m+1}(R)\), and the degree projector sought on
scan~14 is
\[
     \Pi_j=\sum_{n-m+2a=j}E^{(m)}_{aa}.
\]
The sum ranges only over positions that exist. For \(n=0\) it
gives \(1\) in degree zero.

\begin{samepage}
The same formulas turn the multiplication table in the margin
of scan~15 into relations in just two generators. In the free
unital \(R\)-algebra on \(L,B\), read every \(E\) as the
polynomial above. Impose
\[
 E^{(m)}_{ba} E^{(r)}_{dc}
   =\begin{cases}
        E^{(m)}_{bc}&m=r,\ a=d,\\
        0&\text{otherwise},
     \end{cases}
\]
\[
 1=\sum_{m,a}E^{(m)}_{aa},\qquad
 L=\sum_m\sum_{a<m} E^{(m)}_{a+1,a},\qquad
 B=\sum_m\sum_{a>0} E^{(m)}_{a-1,a}.
\]
\end{samepage}
All sums run over existing positions. Evaluation on the free
strings gives a map of the quotient onto the matrix product.
The multiplication and identity relations give a map back by
sending the usual matrix units to the displayed polynomials.
The composites fix every matrix unit on one side and both
generators on the other. Thus the relations suffice.

\subsection{Why the prescribed projectors matter}

Scan~16 requires the images of the \(\Pi_j\) to be the actual
degree projectors on \(M\). Under that condition a unital graded
action of the product above carrying its raising operator to \(L\)
exists precisely under the displayed Lefschetz isomorphisms,
and is unique \cite[scans~15--16]{MS16},
\tome{344}{Theorem~4.5, pp.~305--306}.

Indeed the canonical strings already constructed give the action
by the matrix units, each carrying \(L^av\) to \(L^bv\) within
the indicated string. Conversely, in any such action the diagonal
matrix units split the module into positions. The two opposite
off-diagonal units identify each position with its bottom.
The prescribed grading puts that bottom in degree \(i=n-m\).
Thus \(L^{n-j}\) identifies the positions in degrees \(j\)
and \(2n-j\) in every block for \(j\le n\), proving the
isomorphisms. In degree \(i\le n\), \(L^{n-i+1}\) annihilates
the bottom and is injective on each position in a string starting
earlier. In fact, a position \(a>0\) in this degree is on a
string with \(m=n-i+2a\), and \(a+n-i+1\le m\).
Distinct blocks stay distinct. The bottom must therefore be
exactly \(P^i\). This forces the action on all its translates,
including the lowering.

For \(n=1\) let \(M^0=R\ne0\) and let all other degrees vanish.
Projection \(M_2(R)\times R\to R\) is graded and sends raising to
zero. It sends \(\Pi_1\) to the identity, although \(M^1=0\).
The map from degree zero to degree two fails to be an isomorphism
(\tome{346}{Example~4.7, pp.~307--308}). This is why the extra requirement
on scan~16 is needed.

\paragraph{Sources.}
The local cone and slope arguments in \cite[Chapters~18, 20]{Tome}
and the operator construction and proofs in \cite[Chapters~4--5]{Tome}
are by GPT-6 Astra (OpenAI, ChatGPT Pro mode). The checks of
the component degrees, the rank-four calculation, the range of
positions and the scalar action also occur in that model's
mathematical notes on scans~13--16. The comparison of the two
lowerings also uses the reading by GPT-6.2 Astra (OpenAI,
ChatGPT Work, maximum reasoning effort). The presentation by
relations above spells out the consequence of the matrix words
for Grothendieck's question. That question,
his proposed exterior model and the integral calculation on
unit strings have different scopes. The formulas give operators
on the specified graded module. Realizing them by algebraic
correspondences would require a separate argument.

\bibliographystyle{plain}
\bibliography{Companion}
\end{document}